\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[margin=1.02in,top=.89in,bottom=.89in]{geometry}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\T}{\mathbb T}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\id}{\mathbf 1}
\newcommand{\herm}{\operatorname{Herm}}

\newcommand{\dd}{\,d}

\hypersetup{pdftitle={Integer Hall phases with identical complete electron Green functions}, pdfauthor={Mark Gladden - Astra 6.2}}
\title{Integer Hall phases with identical complete electron Green functions}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can two insulators have different integer Hall conductances if every elementary electron propagator agrees? We construct finite-range lattice Hamiltonians for which the answer is yes, with every charged auxiliary orbital measured. In the bulk, twelve canonical fermion orbitals per cell suffice for a phase connected to a product state and a unit-Hall phase to have identical Green matrices at every frequency, both in the ground state and in the grand-canonical ensemble at zero chemical potential. A second pair has Hall contrast two. At each common static twist on every finite torus its members have identical Green matrices and identical many-body energy spectra, including multiplicities, despite their different twist-integrated ground-state Chern numbers. These exact examples use sextic correlated hopping. A quartic construction keeps the Hall band at bounded energy: only its mediator Green block differs, and the zero-temperature imaginary-axis discrepancy is of order one over the mediator energy. We also prove a converse for independent parity dressings with a common partition and a momentum-independent tagged block. At fixed parent norm bound, gap and number of tagged orbitals, different Hall numbers force a positive separation even if that block is indefinite or singular.
\end{abstract}

\section{What is determined by all single-electron probes?}
Consider an experimenter who can add or remove an electron in any orbital and resolve every matrix element between that probe and any other one. This is a stronger measurement than a local density of states, a traced spectral function or an index computed from a propagator. For a free insulator its answer $(z-h(k))^{-1}$ even determines the Bloch Hamiltonian. We ask whether this complete data set determines the integer Hall phase of an interacting insulator. All orbitals in both systems are measured in a common basis. We do not take a partial trace over an unobservable species.

Here is the simplest example. Start with two opposite unit-Chern bands and decorate every mobile orbital with two local electron orbitals. Our Hall comparison uses the depth-one unitary of Penc and Shastry \cite{pencshastry} to attach an ancillary parity to each mobile electron. A single electron then disturbs its local ancillary state, and its propagator between distinct mobile orbitals vanishes. A local \emph{composite} electron does not pay this price. It sees the original band. To change the Hall conductance without changing even the local elementary propagators, we wind one free band twice around a reciprocal-lattice direction. Its band projectors change and its Chern number doubles, but every orbital-diagonal spectral integral is unchanged. The substantive check is that no entry involving either ancillary orbital reveals the difference.

The Hall number refers throughout to the ground-state Chern number over the two charge-twist angles \cite{ntw}. The corresponding conductance unit is $e^2/h_{\rm P}$ where $h_{\rm P}$ is Planck's constant. All Hall assertions are about the zero-temperature ground state; equality of thermal electron correlators does not imply a quantized charge Hall conductance at positive temperature. For canonical annihilators $f_i$, the complete data at inverse temperature $\beta$ are $G_{ij}(\tau)=-\langle T_\tau f_i(\tau) f_j^\dagger\rangle_\beta$ for all $i,j$. We compare the full matrix-valued spectral functions, or equivalently their exact time or frequency transforms. At positive temperature we use the grand-canonical Gibbs trace on the full unconstrained Fock~space, with uniform physical chemical potential $\mu=0$ unless explicitly varied. We do not condition on an exact total charge: that projection need not preserve the product of the mobile and atomic Gibbs states. Matsubara frequencies refer to the temperature in question. At zero temperature, the imaginary axis includes the in-gap limit at zero.

Orthogonal-fermion constructions separate single-electron propagation from charge transport \cite{orthogonal,bollmann}. At the solvable point of their fractionalized model, Bollmann et al.\ obtain the ground-state electron propagator as a pointwise product of the free propagator and a spatially local, exponentially decaying factor \cite[Eq.~(4) and Supplemental Eqs.~(S8)--(S11)]{bollmann}. This is the antecedent of the mobile entry of \eqref{eq:complete}. Here we match the charged ancillary entries as well, comparing different windings in the bulk and a conjugate pair at the same finite-torus twist. Our Hilbert space contains only physical fermions, and the phases are explicitly related to free insulators times atomic states by onsite unitaries. Green-function indices and many-body invariants can differ in interacting systems \cite{zhao,pangburn}. The distinction here is between equality of an index and equality of the \emph{whole input matrix}. The results neither dispute homotopies of nonsingular Green functions \cite{wang} nor equate derivatives with respect to a magnetic field \cite{streda}.

\begin{theorem}[Exact twins]\label{thm:main}
There are translation-invariant, finite-range, number-conserving Hamiltonians on the same two-dimensional lattice with twelve charge-one canonical orbitals per cell and no Fock-space constraint with the following properties.
\begin{enumerate}
\item One has a gapped path to a product over cells. The other's zero-temperature charge-twist Chern number has absolute value one. Both have unique ground states and a many-body gap uniform in size and charge twists. In the infinite bulk their complete one-electron Green matrices agree at zero temperature and at every positive temperature at physical chemical potential zero.
\item With a different comparison Hamiltonian, the Hall contrast has absolute value two. The same equality now holds on every finite torus at every common static charge twist, and the two many-body energy multisets, including multiplicities, agree at each such twist.
\end{enumerate}
All interactions in these examples have fermionic degree at most six. An exact equality at all finite-torus twists is not claimed for the unit contrast.
\end{theorem}

Sections~\ref{sec:local}--\ref{sec:exact} prove Theorem~\ref{thm:main}. Section~\ref{sec:quartic} replaces each dressed bond by two bonds through a measured mediator, lowering the degree to four at the cost of a small resolvent mismatch. Section~\ref{sec:obstruct} shows why that mismatch cannot vanish in the independent-parity architecture, even with an indefinite onsite block. Section~\ref{sec:precision} quantifies the obstruction and the precision required to see it.

\section{A local reduction for physical electrons}\label{sec:local}
A vertex $i$ labels both the unit cell and the mobile orbital within that cell. Put mobile $c_i$ and auxiliaries $a_i,b_i$ at the same electromagnetic position. All are canonical fermions of charge one. Set $P_x=1-2n_x$, $N_i=n_{a_i}+n_{b_i}$ and $X_i=a_i^\dagger b_i+b_i^\dagger a_i$. For $\Lambda,\Delta>0$ and a finite-range gapped Hermitian hopping $h$, put
\begin{align}
 H_s&=\sum_i\{\Lambda(N_i-1)^2-\Delta X_i\},&
 H_0&=c^\dagger h c+H_s,\nonumber\\
 U_\theta&=\prod_i\exp(i\theta n_{c_i}n_{a_i}),&
 H_\theta&=U_\theta H_0 U_\theta^\dagger. \label{eq:U}
\end{align}
The local ancillary energies are $-\Delta,+\Delta$ on the symmetric and antisymmetric one-particle states, and $\Lambda$ on each of the empty and doubly occupied states. None is removed. If $\spec h$ avoids $(-d,d)$ then the unique grand-canonical ground state at zero chemical potential fills the negative modes and picks the symmetric state at each vertex. Its many-body excitation gap is at least $\min(d,2\Delta,\Lambda+\Delta)$. The construction also defines an infinite-volume quasi-local automorphism, because its even onsite factors commute.

Write $U=U_\pi=U^\dagger$. Conjugating $c_i,a_i,b_i$ gives $c_iP_{a_i},a_iP_{c_i},b_i$, respectively. Thus
\begin{equation}
 H_\pi=\sum_{ij}h_{ij}c_i^\dagger c_j P_{a_i}P_{a_j}
       +\sum_i\{\Lambda(N_i-1)^2-\Delta X_iP_{c_i}\}. \label{eq:sextic}
\end{equation}
Penc and Shastry used the same onsite unitary to dress each fermion species with the other's parity, giving a hopping term with parities at both ends \cite[Eqs.~(19)--(23)]{pencshastry}. They calculated the electron spectrum of a chain and explicitly noted that the transformation applies in higher dimensions.

A distinct-vertex hop contains a term of degree six. The onsite factors commute with every local charge $Q_i=n_{c_i}+N_i$. Couple the free hoppings to a vector potential before conjugation. This gives $H_\pi[A]=UH_0[A]U^\dagger$, with the physical current conjugated as well. In particular $U$ does not depend on the boundary twists and gives an isomorphism of ground-state line bundles over the twist torus. For a filled free band the Slater determinant has curvature equal to the sum of occupied one-body curvatures. On an $L_x\times L_y$ torus in the uniform twist gauge, each occupied curvature at the shifted momentum contributes with Jacobian $1/(L_xL_y)$. As the two twists range from $0$ to $2\pi$, these momentum cells tile the Brillouin zone. Hence its many-body Chern number equals the occupied band Chern number at every size. The ancillary product has zero curvature.

\begin{lemma}[Complete-channel reduction]\label{lem:green}
Fix $\Lambda,\Delta$ and physical chemical potential zero. The full Green function of \eqref{eq:sextic} at every $\beta$, including the ground-state limit, is determined by the individual measures $\mu_i(S)=\langle i|\id_S(h)|i\rangle$. It vanishes between distinct vertices.
\end{lemma}
\begin{proof}
Work in the unconjugated frame. The ancillary state factorizes over vertices. The local partition function is $2(e^{-\beta\Lambda}+\cosh\beta\Delta)$, and $\langle P_a\rangle_\beta=0$: the empty and doubly occupied states cancel and the parity interchanges the two one-electron eigenstates up to sign. Their transitions and the two diagonal charge sectors give
\[
 S_\beta(t)=\langle P_a(t)P_a\rangle_\beta
 =\frac{e^{-\beta\Lambda}+\cosh(\Delta(\beta-2t))}
        {e^{-\beta\Lambda}+\cosh(\beta\Delta)},\qquad 0<t<\beta .
\]
For distinct sites a pair of dressed mobile operators contains independent parities of zero mean. Intervertex ancillary terms are forbidden by conservation of each $N_i$, and mixed mobile--ancillary terms by the independent total mobile and ancillary charges. These observations apply to distinct mobile orbitals even in the same cell when they have separate ancillary pairs.

For positive imaginary time $t$, let $f_\beta(e)=(1+e^{\beta e})^{-1}$, $\nu_i=\int f_\beta\dd\mu_i$, $m_i=1-2\nu_i$ and
\[
 L_i(t)=\int f_\beta(e)e^{et}\dd\mu_i(e),\qquad
 D_i(t)=\int (1-f_\beta(e))e^{-et}\dd\mu_i(e).
\]
Wick contraction gives $\langle n_{c_i}(t)n_{c_i}\rangle=\nu_i^2+L_i(t)D_i(t)$, so $C_i(t):=\langle P_{c_i}(t)P_{c_i}\rangle=m_i^2+4L_i D_i$. In the order $(c_i,a_i,b_i)$ the surviving matrix is
\begin{equation}
 G_i(t)=\begin{pmatrix}
 -S_\beta(t)D_i(t)&0&0\\
 0&g^s_{aa}(t)C_i(t)&m_i g^s_{ab}(t)\\
 0&m_i g^s_{ba}(t)&g^s_{bb}(t)
 \end{pmatrix}. \label{eq:complete}
\end{equation}
Here $g^s$ is the complete two-mode propagator of the displayed four-state atom alone. Explicitly, for $u,v\in\{a,b\}$ it is
$-Z_s^{-1}\sum_{\ell,j} e^{-(\beta-t)E_\ell-tE_j}
\langle\ell|u|j\rangle\langle j|v^\dagger|\ell\rangle$.
The atom is the same in both systems. At zero temperature $S_\infty(t)=e^{-2\Delta t}$ and the Fermi weight becomes the negative-energy indicator. At positive temperature, antiperiodicity supplies the negative times. At zero temperature the hole block follows by interchanging particle and hole contractions, using the same measures. Equivalently these contractions and the atomic transitions build the addition and removal spectral measures directly. Their equality gives identical retarded, advanced and Matsubara matrices, including pole weights.
\end{proof}

The balance of the ancillary particle and hole sectors matters. For a uniform physical chemical potential $\mu$ the parity mean is
\[
 -\frac{e^{-\beta\Lambda}\sinh(\beta\mu)}
 {e^{-\beta\Lambda}\cosh(\beta\mu)+\cosh(\beta\Delta)} .
\]
When it does not vanish, a spatially off-diagonal $c$-propagator survives with the product of the two local means. An orbital-selective bias can likewise spoil the equality. In contrast, the \emph{composite} $c_iP_{a_i}$ is carried back by $U$ to $c_i$, and its two-point function is the full free propagator. This identifies one explicit observable outside the data in Lemma~\ref{lem:green}.

\section{Two ways of changing the Hall number}\label{sec:exact}
On the oriented reciprocal torus use the two-orbital Bloch Hamiltonians
\begin{equation}
 h_q(k)=\sin k_x\,\sigma_x+\sin(qk_y)\,\sigma_y+
   (-1+\cos k_x+\cos(qk_y))\,\sigma_z,\qquad
 q\in\mathbb Z\setminus\{0\}. \label{eq:bands}
\end{equation}
Here the $\sigma_j$ are Pauli matrices. This is a pullback of the elementary two-band model of Qi, Wu and Zhang \cite{qwz}. Its energies are $\pm E_q$, where
\[
 E_q^2=1+2(1-\cos k_x)(1-\cos(qk_y)),\qquad 1\le E_q\le3 .
\]
For $h_1=\boldsymbol d\cdot\boldsymbol\sigma$, the north pole of $\widehat{\boldsymbol d}$ has just one preimage, $(0,0)$, of positive local degree. Fix the sign convention in which the lower band's Chern number is minus this degree, so $C_1=-1$. For general $q$ the torus map $(k_x,k_y)\mapsto(k_x,qk_y)$ has degree $q$, giving $C_q=qC_1$. Energy gaps persist on twisted finite momentum grids.

\paragraph{Bulk equality and the product reference.}
The two orbital-diagonal entries of each band projector are $(1\pm s d_z/E_q)/2$, with $s=1,-1$ denoting the orbital and the upper or lower sign denoting the band. Each diagonal spectral integral against a bounded Borel test function is the integral for $q=1$ pulled back by the above map. Its normalized Haar integral is unchanged, even for negative $q$. Lemma~\ref{lem:green} now gives equality of the three-channel local blocks, and all off-block entries vanish. Take two independent two-band blocks, denoted by their pair of indices. The reference $(1,-1)$ has Hall number zero, while $(2,-1)$ has Hall number $C_1$. There are $2\cdot2\cdot3=12$ measured orbitals in each model and the maximum hopping range for this comparison is two. Every integer occurs as a sum of two nonzero integers. This yields the same bulk Green matrix for every integer Hall number with the same orbital count, \emph{not} with a common fixed range. The same integration argument gives identical bulk grand-potential densities at every uniform chemical potential, since the free-band energies enter through their density of states. For Green matrices at positive temperature, the parity-balance restriction still applies.

To verify triviality of the reference rather than infer it from its Hall number, let $\tau_j$ act on the two blocks. In layer-first order,
\[
 h_{\rm ref}=\id\otimes(\sin k_x\,\sigma_x+d_z\sigma_z)
              +\tau_z\otimes\sin k_y\,\sigma_y,\qquad
 \Gamma=\tau_x\otimes\sigma_y .
\]
The onsite involution $\Gamma$ anticommutes with $h_{\rm ref}$. Thus
$h_s=\cos s\,h_{\rm ref}+\sin s\,\Gamma$, $0\le s\le\pi/2$, has squared energies at least $\cos^2s+\sin^2s=1$. At the endpoint it is an onsite matrix. With the same atom and the same $U$, this proves the gapped charge-preserving path to a product over cells in the first part of Theorem~\ref{thm:main}.

\paragraph{Pointwise pairing and static twists.}
Covering preserves a bulk integral, not a general finite sum with an offset. The comparison of $q$ with $-q$ has a stronger property. At the \emph{same} $k$, $h_{-q}(k)=\overline{h_q(k)}$. Its two energies and diagonal projector entries therefore agree pointwise. On a torus of any dimensions $L_x,L_y$, at common flat twist $\phi$, the grid is $k_j=(2\pi n_j+\phi_j)/L_j$. Every summand in every diagonal measure is identical. Apply the lemma to $(1,-1)$ versus $(1,1)$ to get equality of the full electron matrices. The excitation multisets are identical at each $\phi$ because the one-body energies agree with multiplicity, the auxiliary atoms have the same spectra and $U$ preserves all energies. This also gives equal partition functions under a common chemical-potential shift, which is weaker than Green equality under that shift. The two Hall numbers, zero and $2C_1$, are integrals over the twist torus. Pointwise equality of spectra and Green matrices does not imply equality of ground-state projectors, Berry curvatures or adiabatic current responses. This proves the second part of Theorem~\ref{thm:main}. Complex conjugation of a \emph{real-space} Hamiltonian would in general reverse the applied twist. It is the pointwise Bloch pairing that avoids this issue. For the odd comparison the bulk identity also holds on a finite zero-twist grid when doubling permutes the vertical momenta, i.e., when $L_y$ is odd. No such condition was imposed in the even comparison.

Figure~\ref{fig:thermal} illustrates the two hypotheses that are easiest to lose: charge balance in the thermal state and pointwise pairing on a twisted grid.
\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/thermal-twists.pdf}
\caption{\textbf{What survives a change of ensemble or grid?} (A) Nine-mode thermal Lehmann controls for the complete charged-electron matrix. The three balanced comparisons differ only at roundoff; the diamond is the same finite pair at nonzero chemical potential. These points are checks, not the all-temperature proof. (B) Positive band energies from \eqref{eq:bands} on a single slice of a $4\times5$ torus, $k_x=(2\pi+0.43)/4$. Symbols are the five $k_y=(2\pi n+1.17)/5$ grid values. The $q=1,-1$ dispersions coincide at each momentum; their diagonal projector weights also agree. Doubling the winding preserves the bulk integral, not a general twisted finite sum. The curves show band energies. Separately, at $\beta=2.4$ and $t=0.6$ the odd-contrast local Green matrices on this grid differ by $2.23\times10^{-4}$.}\label{fig:thermal}
\end{figure}

\paragraph{Robustness and a nonsingular example.}
On a fixed finite graph, $h$ and $\bar h$ have identical diagonal spectral measures. Common real onsite scalar potentials and common vertex deletions preserve this relation. At zero temperature a scalar potential $v_iQ_i$ keeps the local auxiliary ground state symmetric if $|v_i|<\Lambda+\Delta$. The resulting equality assumes a definite mobile ground state. Where a Hall interpretation is made the corresponding bulk gap must persist. This observation does not equate finite-twist data under real-space conjugation.

Replacing $\pi$ by a nearby angle in \eqref{eq:U} does not change the energy spectrum. In the ancillary ground state, the transformed mobile operator contains $e^{\pm i\theta n_a}$, whose mean has squared magnitude $\cos^2(\theta/2)$. At zero temperature its onsite autocorrelation is $\cos^2(\theta/2)+\sin^2(\theta/2)e^{-2\Delta |t|}$ by the two one-electron levels. The balanced thermal parity correlator is instead $S_\beta$ in Section~\ref{sec:local}. In the ground state the mobile block is
$\cos^2(\theta/2)(z-h_q(k))^{-1}+\sin^2(\theta/2)D(z)$ where $D$ is the shared local, diagonally energy-shifted propagator. The ancillary blocks remain local: their mobile number factors are polynomials in $n_c$, whose two-time averages depend only on the local measure by Wick's rule. Thus the full difference is at most $2\cos^2(\theta/2)/\eta$ for $\operatorname{Im} z\ge\eta>0$. Exact equality is fine-tuned. A nonvanishing relative bandwidth or noise threshold is not implicit here.

For clarity, exact equality need not arise from an undefined zero-frequency invariant. For one block, write $a=\int d_z/E_1$ with normalized Haar measure. The function
\[
 t\longmapsto\int \sqrt{\sin^2 k_x+\sin^2 k_y+(t+\cos k_x+\cos k_y)^2}\,\dd k
\]
is even and strictly convex (the integrand is strictly convex on a set of positive measure). The shift $(k_x,k_y)\mapsto(k_x+\pi,k_y+\pi)$ proves evenness; the gap at $t=-1$ allows differentiation there. Evenness and strict convexity then give $a<0$. At $\theta=\pi$, $D(0)=D_z\sigma_z$ with $D_z=-\int d_z/[E_1(E_1+2\Delta)]=-a/(2\Delta)+O(\Delta^{-2})$. This follows by adding the positive and negative band weights with their energies shifted away from zero by $2\Delta$. For each auxiliary pair, addition and removal connect the symmetric ground state to the charge-two and charge-zero states at the same gap $\Lambda+\Delta$, with off-diagonal residues of opposite sign. The mobile parity autocorrelation in the $aa$ channel is the same for particle and hole times in magnitude, so its diagonal contribution vanishes at $z=0$, as does $bb$. The auxiliary block has off-diagonals $m_i/(\Lambda+\Delta)$ and zero diagonals. Here $m_i=\pm a\ne0$. Thus the entire $G(0)$ is invertible for sufficiently large $\Delta$. For nonzero imaginary frequency its imaginary part has strict sign by the positive spectral measure, normalized to the identity by the canonical anticommutator. This momentum-independent Green function has zero winding whenever defined. The constant physical spectrum along $U_\theta$ need not prevent a zero of a Green matrix. Indeed at $k=0$, $h_1=\sigma_z$, so the mobile zero-frequency block vanishes when $\tan^2(\theta/2)=1/D_z$ if $D_z>0$. This reconciles a changing Green index with the unchanged Hall response of the correlated current in \eqref{eq:sextic}.

\section{A quartic construction with a visible mediator}\label{sec:quartic}
The degree-six term is not optional in the exact bond of \eqref{eq:sextic}. We now insert a \emph{physical} untagged mediator on each hopping channel. Each bond then has only one independently tagged endpoint. The price is measurable, and can be computed explicitly.

\subsection{A finite-range factor and its Hall band}
Set $A=6$ and $J_0=3$. We need a finite-range rectangular matrix $B_q$ such that $B_qB_q^\dagger=A\id-h_q$. An arbitrary matrix square root need not be finite range. Put $T_x=(\sigma_z-i\sigma_x)/2$, $T_y=(\sigma_z-i\sigma_y)/2$ with displacements $r_x=(1,0)$, $r_y=(0,q)$. For each entry $t=(T_\ell)_{ab}$ include a column
\begin{equation}
 b_{\ell ab}(k)=\sqrt{|t|}\{e_a-e^{-i\arg t}e^{-ik\cdot r_\ell}e_b\}.
 \label{eq:b}
\end{equation}
Sum over $\ell=x,y$ and $a,b=1,2$ in this order. The nonconstant outer-product terms sum to minus the hopping part of $h_q$. The constant diagonal part is $4I_2$ since within each of the two directions the two row and two column occurrences have modulus $1/2$. Adding columns $\sqrt3\,e_1,e_2$ gives the constant $6I_2+\sigma_z$ as required. This fixes ten labels, including their order, common to all models. One can use fixed cell positions for the mediator orbitals and change only the endpoint displacements of their couplings. This subdivision uses the same elementary principle as square-root band constructions \cite{ezawa}.

For $M\ge20$ take the unitarily dressed parent, with independent auxiliary atoms as in \eqref{eq:U} on the two $c$ orbitals, but no tag on the ten $d$ orbitals:
\[
 K_M(k)=\begin{pmatrix} A\id&\sqrt M\,B_q(k)\\
              \sqrt M\,B_q(k)^\dagger&M\id\end{pmatrix}.
\]
The onsite diagonal terms are unchanged, while each $c_i^\dagger d_e$ acquires a factor $P_{a_i}$ and the ancillary $X_i$ acquires $P_{c_i}$. All terms are of degree at most four, counting both creation and annihilation operators. The construction permits correlated hopping, not only density-density interactions. Each block has sixteen canonical orbitals including the two auxiliary pairs.

If $h_qu=\lambda u$, the two-dimensional parent subspace spanned by $(u,0)$ and $(0,B_q^\dagger u)$ has energies
\[
 E_{\pm}(\lambda)=\tfrac12\{M+A\pm\sqrt{(M+A)^2-4M\lambda}\}.
\]
All other eigenvectors, from $\ker B_q$, have energy $M$. Since $B_qB_q^\dagger=A\id-h_q>0$, negative-energy eigenspaces project invertibly onto the occupied eigenspaces of $h_q$. Thus the two Chern bundles are isomorphic. For $1\le|\lambda|\le3$, $E_-(\lambda)$ has the sign of $\lambda$ and absolute value at least
\begin{equation}
 \gamma_M=\frac{2M}{M+A+\sqrt{(M+A)^2+4M}}\,,\qquad \gamma_M\to1 .
 \label{eq:gap}
\end{equation}
Indeed rationalization gives $E_-=2M\lambda/(M+A+\sqrt{(M+A)^2-4M\lambda})$, and the smallest absolute value over the two bands is attained at $\lambda=-1$. Also $|E_-|\le|\lambda|$: the characteristic polynomial evaluated at $\lambda$ is $\lambda(\lambda-A)$, with the positive high-energy root above the target interval. The full many-body gap is at least $\min(\gamma_M,2\Delta,\Lambda+\Delta)$. For $\lambda<0$, the lower-band eigenvector has mediator component $-\sqrt M\,B_q^\dagger u/(M-E_-)$ when its mobile component is $u$. Its normalized mobile weight is therefore
\[
 \left[1+\frac{M(A-\lambda)}{(M-E_-)^2}\right]^{-1}
 \ge [1+(A+J_0)/M]^{-1}.
\]
A local composite $c_iP_{a_i}$ accesses this mobile spectral weight. In particular the construction does not send the Hall carrier to energy $M$.

The reference $(1,-1)$ has a quartic atomic path without extra orbitals. For $h_s$ above, scale the sixteen edge columns for the two layers by $\sqrt{\cos s}$. Replace the remaining four onsite columns by the columns of the positive square root of
\[
 S_s=(A-4\cos s)\id+\cos s(\id\otimes\sigma_z)-\sin s\,\Gamma.
\]
The last two matrices anticommute and contribute eigenvalues $\pm1$ in combination, so $S_s\ge(A-5)\id$. The resulting rectangular $B_s$ has $B_sB_s^\dagger=A\id-h_s$ (compare constant terms and the scaled hopping coefficients). With a single fixed permutation grouping the edge and onsite columns in both layers, it agrees with the original at $s=0$ and is onsite at $s=\pi/2$. The same energy calculation applies since $1\le |h_s|\le3$ in the operator sense. Throughout, only tagged-to-untagged bonds are needed. Therefore the path is finite range, gapped and quartic after dressing.

\subsection{Which entries differ?}
Schur inversion gives two diagonal blocks of the free resolvent:
\begin{align}
 R_c(z)&=(z-M)\,[z^2\id-(M+A)z\id+M h_q]^{-1},\nonumber\\
 R_d(z)&=(z-M)^{-1}\id+\frac{M}{(z-M)^2}B_q^\dagger R_c(z)B_q .
 \label{eq:resblocks}
\end{align}
Adding mediators changes the local measures. Nevertheless $R_c(z)$ in \eqref{eq:resblocks} is a scalar function of $h_q$: its orbital-diagonal integrals, and hence the new local measures, still agree between windings. The enlarged mobile parent is Gaussian, so the Wick calculation in Lemma~\ref{lem:green} with those new measures gives identical tagged and ancillary blocks for the bulk covering pair. The mixed $c,d$ entries vanish by the single parity mean, and the ancillary--mediator entries by the different conserved charges. Since $d$ is not dressed, its free resolvent survives unchanged and is independent of the Fermi occupations. Only this block can differ; Section~\ref{sec:precision} exhibits a point where it does.

Let $\delta_M=\sup_{k\in\T^2,\,\omega\in\mathbb R}\|G^{(1,-1)}(k,i\omega)-G^{(2,-1)}(k,i\omega)\|_{\rm op}$ in the bulk at zero temperature. In \eqref{eq:resblocks} the scalar leading term cancels. The parent gap bounds $\|R_c(i\omega)\|\le(\gamma_M^2+\omega^2)^{-1/2}$. Together with $\|B_q\|^2\le A+J_0$ this yields
\begin{equation}
 \delta_M\le \frac{2(A+J_0)}{M\gamma_M}=\frac{18}{M\gamma_M}.
 \label{eq:upper}
\end{equation}
At $|\operatorname{Re}z|\le W<M$, $\operatorname{Im}z\ge\eta>0$, the analogous bound is $2M(A+J_0)/[(M-W)^2\eta]$. These estimates include all 32 electron orbitals and hold at the actual Matsubara frequencies for every temperature at $\mu=0$. Near real energy $M$ the bound gives no protection. Onsite energies grow as $M$ and hopping amplitudes as $\sqrt M$. The absolute metric in \eqref{eq:upper} is not a relative-error or bounded-bandwidth metric.

\section{When a compressed electron resolvent determines the Hall phase}
\label{sec:obstruct}
Why does the mediator retain any trace of the Hall band? We allow a more general free mobile parent on $m$ tagged orbitals and $n$ untagged orbitals per cell:
\begin{equation}
 K(k)=\begin{pmatrix} A&V(k)\\V(k)^\dagger&D(k)\end{pmatrix},
 \qquad R(k,z)=[(z\id-K(k))^{-1}]_{UU}.
 \label{eq:parent}
\end{equation}
The subscript $UU$ denotes the same fixed untagged orbital subspace at all $k$ and in both models to be compared. The blocks are smooth and periodic. Every tagged mode $c_i$ has a separate ancillary pair $(a_i,b_i)$ and the parity dressing is $U_\pi=\prod_{i\,{\rm tagged}}\exp(i\pi n_{c_i}n_{a_i})$; no angle is variable here. Untagged modes remain physical and unchanged. There are no extra interaction terms outside this ansatz.

\begin{lemma}[Degree constraint]
For this construction the physical Hamiltonian has degree at most four if and only if the free parent has no hopping between distinct tagged modes, including their spatial translates.
\end{lemma}
\begin{proof}
A hop $t c_i^\dagger c_j$, $i\ne j$ between tagged modes contributes $4t c_i^\dagger c_j n_{a_i}n_{a_j}$ after conjugation. Its normally ordered monomial has a distinct creation and annihilation index set. The normal-ordered monomials form a basis on the full Fock space. Neither another hop nor any onsite atom term can cancel this coefficient. Conversely, a tagged onsite energy has no parity factor, a tagged--untagged hop has one and untagged hops have none. The transformed atoms have degree at most four.
\end{proof}

In particular $A$ must be diagonal and constant in the physical tagging basis. The following theorem actually applies to any constant Hermitian $A$, not necessarily diagonal in that basis. We use $C_\pm$ for the first Chern number of the positive or negative spectral bundle of an invertible Hermitian family.

\begin{theorem}[Regular-slice recovery]\label{thm:slice}
Suppose $K$ has gap $(-\gamma,\gamma)$ and its tagged block $A$ is constant. For any $\lambda\in(-\gamma,\gamma)\setminus\spec A$, $R(k,\lambda)$ is invertible for all $k$, and
\begin{equation}
 C_-(K)=C_+(R(\cdot,\lambda)).
 \label{eq:recovery}
\end{equation}
The matrix $R$ is the exact canonical Green submatrix of the untagged modes. It does not require a quasiparticle approximation.
\end{theorem}
\begin{proof}
Conjugation leaves the untagged observables unchanged. Their correlator before conjugation is exactly that of the Gaussian mobile parent independent of the atomic sector. The anticommutator spectral propagator of a quadratic Hamiltonian is its one-body resolvent, at zero or positive temperature, so compression gives $R$. The charge-twist argument in Section~\ref{sec:local} identifies the physical Hall number with $C_-(K)$.

For the bundle identity we apply the Schur-complement congruence of Ding and Queiroz \cite[Supplement, Sec.~II.1, Eqs.~(S26)--(S28)]{ding} to $K-\lambda\id$. Their proof also covers a dispersive $A(k)$ invertible after shifting at every $k$. In our sign convention it gives $C_-(K)=C_-(A-\lambda\id)+C_+(R(\cdot,\lambda))$. To see the signs, write $A_\lambda=A-\lambda\id$ and
$S_\lambda=D-\lambda\id-V^\dagger A_\lambda^{-1}V$. Block elimination gives $R(k,\lambda)=-S_\lambda^{-1}$. To see what topological information survives elimination, set
\[
 T_t=\begin{pmatrix}\id&0\\ tV^\dagger A_\lambda^{-1}&\id\end{pmatrix}.
\]
At $t=1$, $T_t\,\diag(A_\lambda,S_\lambda)\,T_t^\dagger=K-\lambda\id$. Thus $S_\lambda$ is invertible and all congruences $0\le t\le1$ remain invertible. Compactness makes the gap along the homotopy uniform. The occupied Chern number is additive on the block diagonal endpoint and $C_-(A_\lambda)=0$ because $A_\lambda$ is constant. Shifting the reference energy inside the gap of $K$ does not change its occupied bundle. Finally, $-S_\lambda^{-1}$ has the sign opposite to $S_\lambda$ on each eigenspace. This proves \eqref{eq:recovery}.
\end{proof}

The evaluation energy $\lambda$ is a spectral argument of a \emph{fixed} Hamiltonian and state, not a new chemical-potential intervention. In the gap, complementary minors or the Schur determinant identity give
\begin{equation}
 \det R(k,\lambda)=\frac{\det(\lambda\id-A)}
                          {\det(\lambda\id-K(k))}.
 \label{eq:jacobi}
\end{equation}
The identity at eigenvalues of $A$ follows by continuity. Thus any $m+1$ distinct real-energy slices strictly in the gap include one regular slice, common to all momenta. If two such models agree on those same slices, that slice is regular for both by \eqref{eq:jacobi}. If they agree on the imaginary axis, analytic continuation gives agreement there as well. At one positive temperature, equality on the infinite sequence of fermionic Matsubara frequencies is enough for the untagged data: the entries are finite-dimensional rational functions at each $k$ and a nonzero rational difference has only finitely many zeros. None of these exact statements prescribes stable continuation from finitely many noisy point samples. They imply that within this architecture, different Hall integers prohibit exact complete-data twins.

Singular onsite blocks are not an empty caveat. For example let $A=0$, $D(k)=\diag(0,h_q(k))$, and $V=(1,\epsilon,i\epsilon)$ with $\epsilon=0.1$. At $\epsilon=0$ an atomic dimer has eigenvalues $\pm1$ and the other orbitals carry $h_q$. Turning on $\epsilon$ changes the matrix by norm $\sqrt2\,\epsilon$. The gap stays open and the occupied Chern number is $C_q$. Equation~\eqref{eq:jacobi} makes $R(k,0)$ singular at every $k$, while \eqref{eq:recovery} works throughout the punctured common gap. The hypothesis on $A$ cannot be removed without replacement. Invertibility of $A(k)-\lambda\id$ for every $k$ and vanishing occupied Chern number at that energy suffice for \eqref{eq:recovery}. Without this last condition it can fail: if $K=\diag(h_q(k),2)$ with just the last orbital retained, then $R=(z-2)^{-1}$ whatever $q$ is. That eliminated block is dispersive, exactly the situation that costs degree six for separate tags.

In pole-expanded Hamiltonians, Thunstr\"om and Held also detach a regular auxiliary block adiabatically \cite[Supplement, Eqs.~(S.10)--(S.14)]{thunstrom}; see also \cite{pole} and other lattice projections \cite{latent,braid}. Our use of the bundle identity is specific: independent parity dressing leaves the measured untagged channel unchanged, and quartic degree forces a constant tagged block. Its fixed exceptional energies can be avoided even when zero is singular. The next theorem turns this into a uniform imaginary-axis separation. None of these architecture-specific implications is a converse for arbitrary quartic interactions.

\section{A lower bound at fixed resources}\label{sec:precision}
Use identical orbital labels and energy units for two compared models and set
\[
 \delta_U=\sup_{k\in\T^2,\,\omega\in\mathbb R}
 \|R_1(k,i\omega)-R_2(k,i\omega)\|,\qquad
 \delta_{\rm full}=\sup_{k,\omega}\|G_1(k,i\omega)-G_2(k,i\omega)\|.
\]
These are zero-temperature imaginary-axis operator norms. The bound uses the number of tagged orbitals, not the number of retained ones.

\begin{lemma}[Separation at opposite bundle sign]\label{lem:separation}
For two continuous invertible Hermitian matrix families $R_1,R_2$ on the same trivial bundle, suppose every positive eigenvalue in each family is at least $p>0$ and every negative eigenvalue is at most $-n_0<0$. If their positive bundles have different Chern numbers, then $\sup_k\|R_1-R_2\|\ge p+n_0$.
\end{lemma}
\begin{proof}
Let $P_j$ be their positive projectors. If $\|P_1-P_2\|<1$ everywhere, projection onto $\operatorname{ran}P_2$ restricts injectively to $\operatorname{ran}P_1$ and conversely. The ranks coincide and this continuous fiberwise map is a bundle isomorphism. Hence there is a point where the norm equals one. In finite dimension the Hermitian difference has an eigenvector with eigenvalue $+1$ or $-1$. Equality of the extremal quadratic form forces it into $\operatorname{ran}P_1\cap\ker P_2$ or the reversed pair. Its quadratic form on $R_1-R_2$ has absolute value at least $p+n_0$.
\end{proof}

\begin{theorem}[Uniform separation]\label{thm:bounded}
In \eqref{eq:parent}, take two parents with $m$ tagged orbitals, constant possibly different $A_j$, common gap $(-\gamma,\gamma)$ and $\|K_j(k)\|\le J$. If their occupied Chern numbers differ, put
\[
 N=2m+1,\quad {\cal B}=J+\gamma/4+4NJ^2/\gamma,\quad
 \alpha=1-\frac4\pi\arctan(1/2).
\]
Then the complete Green matrices of the corresponding dressed models satisfy
\begin{equation}
 \delta_{\rm full}\ \ge\ \delta_U\ \ge\
 \frac4\gamma\left(\frac{\gamma}{2{\cal B}}\right)^{1/\alpha}>0 .
 \label{eq:lower}
\end{equation}
\end{theorem}
\begin{proof}
Take the $N$ midpoints $\lambda_j=-\gamma/4+(j+1/2)\gamma/(2N)$, $0\le j<N$. They have spacing $2a$ with $a=\gamma/(4N)$. Each eigenvalue of the two constant $A$ blocks rules out at most one midpoint within distance strictly less than $a$. There are at most $2m$ such eigenvalues in total. A surviving $\lambda_*$ is at distance at least $a$ from both spectra, independently of $k$. Hence
$\|S_{\lambda_*}\|\le J+\gamma/4+J^2/a={\cal B}$ for both families, since $V,D$ are compressions between subspaces of $K$. Both sets of eigenvalues of $R(\lambda_*)$ have absolute value at least $1/{\cal B}$. Theorem~\ref{thm:slice} and Lemma~\ref{lem:separation} give a real-slice mismatch at least $2/{\cal B}$.

It remains to transfer this conclusion to the norm in the theorem, not to a different data metric. Fix $k$ and unit vectors $u,v$. The analytic scalar function $F(z)=u^\dagger(R_1-R_2)(k,z)v$ satisfies $|F|\le M_0=4/\gamma$ on $|z|\le\gamma/2$ by the parent gap. On the imaginary diameter $|F|\le\delta_U$. In the right half of the disk the harmonic measure of the diameter is
$w(z)=1-(4/\pi)\operatorname{Re}\arctan(2z/\gamma)$. Its values are one on the open diameter and zero on the open semicircle (use the logarithm formula for $\arctan$). The subharmonic maximum principle for $\log|F|$, or the two-constants theorem \cite{trefethen}, gives
$|F(x)|\le M_0(\delta_U/M_0)^{w(x)}$ for $0<x<\gamma/2$. Reflect the half-disk to cover negative $x$ and take limits for zeros. The imaginary-axis resolvent bound gives $\delta_U\le 2/\gamma=M_0/2$. Also $w(|x|)\ge\alpha$ for $|x|\le\gamma/4$. Taking the supremum over $u,v,k$ bounds the real-slice mismatch by $M_0(\delta_U/M_0)^\alpha$. Combining the two inequalities proves \eqref{eq:lower}. Compression cannot increase operator norm.
\end{proof}

There is a separate real-frequency, finite-linewidth consequence. If $|\lambda|\le\gamma/4$ then $d_0=3\gamma/4$ separates $\lambda$ from $\spec K$. For $x=\lambda-E$,
$\operatorname{Re}(x+i\eta)^{-1}-x^{-1}=-\eta^2/[x(x^2+\eta^2)]$.
By functional calculus and compression the operator-norm difference between $\herm R(\lambda+i\eta)$ and $R(\lambda)$ is at most $\eta^2/d_0^3$. Here $\herm X=(X+X^\dagger)/2$ is the Hermitian part, not the entrywise real part. Thus at least one node of the preceding grid satisfies
\[
 \sup_k\|R_1(k,\lambda_j+i\eta)-R_2(k,\lambda_j+i\eta)\|
 \ge 2/{\cal B}-128\eta^2/(27\gamma^3).
\]
At a safe node the Hermitian part still identifies the positive bundle if $\eta^2<27\gamma^3/(64{\cal B})$, by a straight-line perturbation preserving its gap. These are sufficient conditions with all momenta known, not finite-mesh certification. The constant in \eqref{eq:lower} scales as inverse energy under common energy rescaling. It is deliberately conservative. For the singular-block example with $m=1$, $J=3.2$, $\gamma=0.8$ it is $2.33\times10^{-6}$.

\subsection{The residual signal of the explicit model}
For the family \eqref{eq:b}, a much stronger statement is possible. At zero frequency \eqref{eq:resblocks} reduces to
\begin{equation}
 R_{d,q}(0)=-M^{-1}[\id+B_q^\dagger h_q^{-1}B_q].
 \label{eq:witness}
\end{equation}
The vector $B_q^\dagger u$ for $h_qu=\lambda u$ has eigenvalue $-A/(M\lambda)$ for $R_{d,q}(0)$, while each vector in $\ker B_q$ has eigenvalue $-1/M$. Hence the positive bundle is isomorphic to the negative bundle of $h_q$. Its eigenvalues are at least $2/M$, and the negative eigenvalues are at most $-1/M$. Lemma~\ref{lem:separation} gives a discrepancy of at least $3/M$ for unequal Chern numbers under any common labeling with this factorization.

For the particular columns \eqref{eq:b}, one can compute a single stronger witness without searching a grid. At $(0,\pi)$, $h_1=-\sigma_z$ and $h_2=\sigma_z$. Set $X=[B_1^\dagger,B_2^\dagger]$, $H=\diag(-1,1,-1,1)$. Then $W=B_1^\dagger h_1^{-1}B_1-B_2^\dagger h_2^{-1}B_2=XHX^\dagger$. Direct inner products of \eqref{eq:b} give
\[
 X^\dagger X=\begin{pmatrix}
 7&0&4&1\\0&5&-1&4\\4&-1&5&0\\1&4&0&7
 \end{pmatrix}.
\]
The determinant identity for $XHX^\dagger$ yields
$\det(x\id_{10}-W)=x^6\det(x\id_4-HX^\dagger X)=x^6(x^4-104x^2+320)$.
The largest absolute root gives, together with \eqref{eq:upper},
\begin{equation}
 \frac{\sqrt{52+4\sqrt{149}}}{M}\le \delta_M\le\frac{18}{M\gamma_M}.
 \label{eq:theta}
\end{equation}
The spectator block cancels in the two-layer comparison. This proves order $M^{-1}$ in the full zero-temperature imaginary-axis norm as $M\to\infty$, without assuming this particular point attains its supremum. Achieving discrepancy at most $\varepsilon$ in this family requires mediator energies at least $\sqrt{52+4\sqrt{149}}/\varepsilon$ and nonzero hopping amplitudes of order at least $\varepsilon^{-1/2}$. This precision cost describes the construction, not all possible quartic Hamiltonians.

Figure~\ref{fig:witness} separates what one point proves from what a mesh happens to sample.
\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/quartic-witness.pdf}
\caption{\textbf{A small signal is not an absent signal.} (A) Inner products of the four columns of $X$ at $(0,\pi)$, entering the exact characteristic polynomial above. (B) For the stated incidence labels, the shaded interval bounds $M\delta_M$ on the continuous imaginary axis: its lower edge is the exact single-point value $\sqrt{52+4\sqrt{149}}$, and its upper edge is $18/\gamma_M$. Each cross is a maximum over four momenta and seven imaginary frequencies, not a continuum supremum. None of the four momenta is $(0,\pi)$. The figure does not assert a zero-frequency measurement in a positive-temperature Matsubara data set.}\label{fig:witness}
\end{figure}

\section{Controls and limits of the comparison}
We checked the formulas in three representations: finite Fock-space matrices and Lehmann sums, Bloch-resolvent computations and exact symbolic arithmetic for the one-point polynomial. Table~\ref{tab:checks} gives representative values, with entrywise maxima for the finite Fock-space comparisons and operator norms for the resolvent witness. The exact Hall assertions use the bundle arguments above, not Chern-number extrapolations from grids. Finite Fock-space checks verify operator identities and signs, not a two-dimensional Hall experiment.
\begin{table}[!htb]\centering\small
\caption{Controls for the stated models, in hopping-energy units. The imaginary-axis interval in the last row consists of rigorous bounds, not mesh estimates.}\label{tab:checks}
\begin{tabular}{@{}p{.65\linewidth}r@{}}\toprule
Comparison & Result\\\midrule
Nine-mode complete Green difference on a conjugate graph pair, five spectral arguments & $5.16\times10^{-16}$\\
Same pair before parity dressing & $2.02$\\
Nine-mode thermal difference at $\beta=0.5,1.7,5$ (largest) & $2.44\times10^{-15}$\\
Thermal difference with $\mu=0.35$, $\beta=1.7$ & $9.18\times10^{-5}$\\
Incidence-factorization residual on the test points (largest observed) & $1.78\times10^{-15}$\\
Fixed point $M\|R_{d,1}-R_{d,2}\|$ at $(0,\pi),z=0$ & $10.041226\ldots$\\
$\delta_{20}$ from \eqref{eq:theta} & $[0.50206,1.20365]$\\\bottomrule
\end{tabular}
\end{table}

The balance test in the fourth row restores an otherwise missing channel by changing the ensemble. For the singular example we also tested $\lambda=\pm0.2$, comparing the parent and $R(\lambda)$ by normalized-overlap plaquettes \cite{fhs}. Both $21^2$ and $31^2$ meshes return $-q$ for $q=1,2$, and $R(0)$ is singular as predicted. Conversely a mesh lacking $(0,\pi)$ can underestimate even the single-point witness. The 27 even-contrast checks comprise three sizes, three twist vectors and three temperatures, with one time per temperature; they are not a scan over all twists or times. At $\beta>0$ the discrete fermionic Matsubara set has no zero node, so the particular bound \eqref{eq:theta} is not a claim about an arbitrary fixed-temperature sampling grid.

\noindent\parbox{\linewidth}{In a writable copy, \texttt{controls/run.py} replays the computations. \texttt{figures/verify.py} checks the frozen plot inputs.}

The exact and approximate results answer different questions. Complete canonical-electron data at balanced chemical potential are compatible with distinct invertible Hall phases for the explicit sextic Hamiltonians. Static twists and full energy spectra still need not resolve the even Hall comparison. For the quartic family the resolution required may be arbitrarily fine, but each fixed family member remains distinguishable. The general problem of exact twins for arbitrary strictly quartic interactions, and the odd-contrast problem at every finite-volume static twist, are not decided here.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. GPT-6.1 Sol and GPT-6 Astra Pro assisted with the mathematical development; Astra 6.2 assisted with literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}